\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem*{question}{Open questions}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\val}{\operatorname{val}}

\title{Diophantine tuples modulo prime powers}
\author{Robert Foster}
\date{January 2027}
\begin{document}
\maketitle

\begin{abstract}
Let $M(n)$ be the largest size of a set of distinct nonzero residues modulo $n$ such that $ab+1$ is a square modulo $n$ for any two different elements $a,b$ of the set; here $0$ counts as a square. Over finite fields this is the size of the largest Diophantine tuple, which has been studied in detail; modulo composite numbers we found no exact values in the literature. We prove $M(2^k)=2^{k-2}$ for $k\ge3$ and $M(3^k)=3^{k-1}+1$ for $k\ge1$. For every odd prime $p$ we prove an exact formula for $M(p^2)$ in terms of a weighted clique problem modulo $p$, and for every odd prime $p$ and every $k\ge2$ we prove that $M(p^k)=(W(p)+1)p^{k-1}+O(p^{k-3/2})$, where $W(p)$ is the size of the largest strong Diophantine tuple in $\F_p$ with nonzero squares; the error term uses a bound of Kim, Yip and Yoo on Diophantine tuples in $\F_p$. With their bound on strong Diophantine tuples, this gives $M(p^2)\le p^{3/2}/\sqrt2+O(p)$. The exact formula for $p^2$ holds, by the same proof, when $ab+1$ is replaced by $ab+t$ for any $t$ prime to $p$, with one change. The results for $2^k$ with $k\ge3$, for $3^k$, and for $p^2$ with $ab+1$ and with $ab+t$ are formally verified in Lean~4. For $p^k$ with $k\ge2$, Lean verifies the two bounds behind the formula in a more explicit form: the lower bound for any strong tuple, and the upper bound with the number of nonzero classes modulo $p$ that the set meets in place of the bound from the literature. That bound, and the results that use it, are not formalized. All results agree with exact computer searches, with separately written programs, in every case we computed.
\end{abstract}

\section{Introduction}

A \emph{Diophantine $m$-tuple} is a set of $m$ positive integers such that the product of any two of them, plus one, is a perfect square. The name goes back to Diophantus, who found four positive rationals with this property; Fermat found the integer quadruple $\{1,3,8,120\}$. The theory is now large; see Dujella's book~\cite{DujBook}. Over a finite field $\F_q$ one asks for the largest set of nonzero elements in which $ab+1$ is a square for all $a\ne b$. Dujella and Kazalicki~\cite{DK} counted such tuples in $\F_p$ and showed that large ones exist; Mani and Rubinstein-Salzedo~\cite{MRS} computed the measure of the set of tuples over the $p$-adic integers $\Z_p$; Shparlinski~\cite{Shp} improved the error terms of the counts; Kim, Yip and Yoo~\cite{KYY,KYY2} gave upper bounds and explicit constructions for the largest size, and G\"ulo\u{g}lu and Murty~\cite{GM} related the question to the Paley graph conjecture.

In this paper we ask the same question modulo an integer $n$.

\begin{definition}
A set $A$ of residues modulo $n$ is \emph{good} if $0\notin A$ and $ab+1$ is a square modulo $n$ for any two different $a,b\in A$. Here $0$ counts as a square. Let $M(n)$ be the largest size of a good set.
\end{definition}

For a prime $p$, a good set modulo $p$ is a Diophantine tuple in $\F_p$ in the sense of~\cite{DK,KYY}. For composite $n$ we have found no exact values in the literature (Section~\ref{sec:earlier}). The first values are
\[
\begin{array}{c|ccccccccccccccc}
n & 2&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\\hline
M(n) &1&2&2&2&3&3&2&4&4&4&4&4&5&4&4
\end{array}
\]
They are irregular for general $n$, and the simple product rule $M(ab)=M(a)M(b)$ for coprime $a,b$ fails in most cases. For prime powers the picture is clear, and this is what we study.

\subsection*{Results}

\begin{theorem}\label{thm:two}
$M(2)=1$, $M(4)=2$, and $M(2^k)=2^{k-2}$ for every $k\ge3$.
\end{theorem}

\begin{theorem}\label{thm:three}
$M(3^k)=3^{k-1}+1$ for every $k\ge1$.
\end{theorem}

The key steps of both proofs are the ones Mani and Rubinstein-Salzedo use for $\Z_2$ and $\Z_3$ in~\cite[Sections~2 and~4]{MRS}: a number prime to $2$ is a square modulo $2^k$ with $k\ge3$ exactly when it is $1$ modulo $8$, and two units in the same class modulo $3$ give $ab+1\equiv2\pmod3$. The formulas for the largest sets are not stated there, but they follow quickly, and we claim little novelty for them.

For an odd prime $p$ we sort the units modulo $p^2$ into the $p-1$ classes modulo $p$. For a class $c\in\F_p^\times$ let
\[
w(c)=\begin{cases} p, & c^2+1 \text{ is a nonzero square in } \F_p,\\ 2, & c^2+1=0,\\ 1, & \text{otherwise.}\end{cases}
\]
For a set $S\subseteq\F_p^\times$, let $\val(S)$ be the sum of $w(c)$ over $c\in S$, except that a class $c$ that has a \emph{partner} $d\in S$, $d\ne c$, with $cd+1=0$ counts $1$. Call $S$ a \emph{clique} if $cd+1$ is a square in $\F_p$ (possibly $0$) for all $c\ne d$ in $S$.

\begin{theorem}\label{thm:p2}
For every odd prime $p$,
\[
M(p^2)=p-1+\max\{\val(S): S\subseteq\F_p^\times \text{ a clique}\}.
\]
\end{theorem}

The term $p-1$ counts the nonzero multiples of $p$, which fit with everything. The maximum is a weighted clique problem on $p-1$ vertices, so $M(p^2)$ is easy to compute for large $p$, while a direct search modulo $p^2$ is hard. Table~\ref{tab:p2} lists the values for $p<75$.

Let $W(p)$ be the largest size of a set $S\subseteq\F_p^\times$ such that $cd+1$ is a \emph{nonzero} square for all $c,d\in S$, including $c=d$. In the language of~\cite{KYY} this is a strong Diophantine tuple with nonzero squares.

\begin{theorem}\label{thm:pk}
Let $p$ be an odd prime and $k\ge2$. Then
\[
(W(p)+1)\,p^{k-1}-1\;\le\; M(p^k)\;\le\;(W(p)+1)\,p^{k-1}-1+T\,(p^{k-2}+2),
\]
where $T\le\sqrt{p-1}+4$ is the size of the largest Diophantine tuple in $\F_p$. In particular $M(p^k)=(W(p)+1)p^{k-1}+O(p^{k-3/2})$, uniformly in $k$.
\end{theorem}

The bound $T\le\sqrt{p-1}+4$ is Theorem~1.5(2) of~\cite{KYY}. The same paper bounds strong tuples, and this gives the growth of $M(p^2)$.

\begin{corollary}\label{cor:growth}
For every odd prime $p$,
\[
M(p^2)\le p\left(\sqrt{\tfrac{p-1}{2}-\tfrac34}+\tfrac12\right)+p+2\sqrt{p-1}+7 = \frac{p^{3/2}}{\sqrt2}+O(p).
\]
\end{corollary}

Finally we replace $ab+1$ by $ab+t$. Let $M_t(n)$ be defined like $M(n)$ with $ab+t$ in place of $ab+1$, and let $w_t$, $\val_t$ and $t$-cliques be defined like $w$, $\val$ and cliques with $c^2+t$ and $cd+t$ in place of $c^2+1$ and $cd+1$.

\begin{theorem}\label{thm:shift}
Let $p$ be an odd prime and $t$ an integer prime to $p$. Then
\[
M_t(p^2)=\epsilon_t(p-1)+\max\{\val_t(S): S\subseteq\F_p^\times \text{ a $t$-clique}\},
\]
where $\epsilon_t=1$ if $t$ is a square modulo $p$ and $\epsilon_t=0$ otherwise.
\end{theorem}

Theorem~\ref{thm:shift} is verified in Lean, and it is confirmed by exact computation for $t=-1$ and every odd prime $p\le71$ (for $p\equiv1\pmod 4$ through the symmetry below and Table~\ref{tab:p2}), for $t=\pm2,\pm3$ and $p\le29$, and for $t=\pm5,\pm6,\pm7$ and $p\le31$.

When $-1$ is a square modulo $n$, the map $a\mapsto ua$ with $u^2=-1$ turns a good set for $t$ into one for $-t$, so $M_t(n)=M_{-t}(n)$; this is also verified in Lean.

\section{Earlier work}\label{sec:earlier}

We searched (on 31 December 2026 and 1 and 2 January 2027) OpenAlex, zbMATH, arXiv, Zenodo, GitHub and the OEIS for Diophantine tuples modulo $n$, in rings $\Z/n\Z$, modulo prime powers, and for the first values of $M(n)$. The closest works are the ones cited above. They treat finite fields~\cite{DK,Shp,KYY,KYY2,GM}, products of $k$ elements plus one in $\F_p$~\cite{HKM}, the $p$-adic integers~\cite{MRS}, integers~\cite{Duj02,Duj04,Duj26,Yip}, congruence conditions modulo $4$ for integer tuples~\cite{Duj98}, and the problem of Diophantus modulo a prime~\cite{HJ}. The shifted condition $ab+t$ is the property $D(t)$ of the integer theory; over finite fields it is treated in~\cite{KYY}. We found no exact values of $M(n)$ for composite $n$ and no formula for prime powers.

\section{Powers of two and three}\label{sec:23}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
The values for $k\le2$ are checked directly. Let $k\ge3$. An odd number is a square modulo $2^k$ exactly when it is $1$ modulo $8$.

\emph{Construction.} $A=\{2\}\cup\{4i:1\le i<2^{k-2}\}$ has $2^{k-2}$ elements, and for $a\ne b$ in $A$ the product $ab$ is divisible by $8$, so $ab+1\equiv1\pmod 8$ is a square.

\emph{Upper bound.} Let $A$ be good. Two elements that are $2$ modulo $4$ would give $ab+1\equiv5\pmod8$, so there is at most one. Two odd elements in the same class modulo $4$ would give $ab+1\equiv2$ or $6\pmod 8$, which is not a square, since its exact power of $2$ is $2^1$; so there are at most two odd elements. If $A$ has an odd element $b$, then for every even $a\in A$ the odd number $ab+1$ must be $1$ modulo $8$, so $8\mid a$; then $|A|\le2+(2^{k-3}-1)\le2^{k-2}$. Otherwise $A$ has at most one element that is $2$ modulo $4$ and at most $2^{k-2}-1$ nonzero multiples of $4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
\emph{Construction.} $A=\{1,-1\}\cup\{3i:1\le i<3^{k-1}\}$. Here $1\cdot(-1)+1=0$, and every other product plus one is $1$ modulo $3$, hence a square modulo $3^k$ by Lemma~\ref{lem:hensel} below.

\emph{Upper bound.} Two units in the same class modulo $3$ give $ab+1\equiv2\pmod 3$, which is not a square. So $A$ has at most one element in each of the classes $1$ and $2$, and at most $3^{k-1}-1$ nonzero multiples of $3$.
\end{proof}

\section{Prime squares}\label{sec:p2}

Throughout, $p$ is an odd prime. We use two facts about squares modulo $p^k$.

\begin{lemma}[Hensel]\label{lem:hensel}
If $u$ is an integer with $p\nmid u$ and $u$ is a square modulo $p$, then $u$ is a square modulo $p^k$ for every $k$.
\end{lemma}

\begin{lemma}\label{lem:val}
If $z$ is a square modulo $p^k$ and $p^j$ is the exact power of $p$ dividing $z$, with $j<k$, then $j$ is even.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:p2}, upper bound]
Let $A$ be good modulo $p^2$. Every element of $A$ is a unit or a nonzero multiple of $p$; there are at most $p-1$ of the latter. Group the units of $A$ by their class modulo $p$, and let $S$ be the set of classes that occur. For $x\ne y$ in $A$, $xy+1$ is a square modulo $p^2$, hence modulo $p$, so $S$ is a clique. It remains to show that the units of $A$ number at most $\val(S)$.

A class has at most $p$ elements. If $c^2+1$ is not a square modulo $p$, two elements $x,x'$ of class $c$ would give $xx'+1\equiv c^2+1$, not a square: the class has at most one element. If $c^2+1=0$, then $xx'+1\equiv0\pmod p$, and by Lemma~\ref{lem:val} it must be $0$ modulo $p^2$, so $x'\equiv -x^{-1}\pmod{p^2}$: the class has at most two elements. Finally, if $c\ne d$ in $S$ with $cd+1=0$, then for $x$ in class $c$ and $y$ in class $d$ again $xy\equiv-1\pmod{p^2}$, so each $x$ has only one possible partner $y$ and vice versa; two elements in class $c$ would need the same partner $-x^{-1}=-x'^{-1}$, so $x=x'$. Hence both classes have at most one element. Adding up over the classes gives at most $\val(S)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p2}, construction]
Let $S$ be a clique. Take all $p-1$ nonzero multiples of $p$; all $p$ lifts of each class $c\in S$ with $w(c)=p$ and no partner in $S$; the pair $\{x,-x^{-1}\}$ for a class with $c^2+1=0$ and no partner; and one lift of every other class of $S$, chosen so that partners $c,d$ get lifts $x,y$ with $xy\equiv-1\pmod{p^2}$. For any two chosen units $x\ne y$, either $xy+1\equiv0\pmod{p^2}$, or $xy+1$ is a nonzero square modulo $p$ (the classes form a clique, and a class is taken whole only if $c^2+1$ is a nonzero square), and then Lemma~\ref{lem:hensel} applies. A multiple $x$ of $p$ and any $y$ give $xy+1\equiv1$ modulo $p$, again a square by Lemma~\ref{lem:hensel}. The set has $p-1+\val(S)$ elements.
\end{proof}

\begin{table}[t]
\centering
\caption{$M(p^2)$ for odd primes $p<75$. Every value comes from an exhaustive search. Each was found by two independently written programs; the values for $p\ge37$ were predicted by the formula before the searches.}\label{tab:p2}
\setlength{\tabcolsep}{2.5pt}\small\begin{tabular}{r|rrrrrrrrrrrrrrrrrrrr}
$p$ & 3&5&7&11&13&17&19&23&29&31&37&41&43&47&53&59&61&67&71&73\\\hline
$M(p^2)$ & 4&7&14&32&28&51&58&91&116&124&184&204&173&235&265&353&306&401&426&438\\
$W(p)$ & 0&0&1&2&1&2&2&3&3&3&4&4&3&4&4&5&4&5&5&5
\end{tabular}
\end{table}

\section{Higher powers}\label{sec:pk}

\begin{proof}[Proof of Theorem~\ref{thm:pk}]
The lower bound: let $S$ be a strong tuple of size $W(p)$ with nonzero squares. All lifts of the classes in $S$ modulo $p^k$, $W(p)\,p^{k-1}$ of them, together with the $p^{k-1}-1$ nonzero multiples of $p$, form a good set by Lemma~\ref{lem:hensel}.

The upper bound: let $A$ be good modulo $p^k$. The multiples of $p$ in $A$ are at most $p^{k-1}-1$. A class $c$ with $c^2+1$ not a square has at most one element, as before. Call a class \emph{linked} if it has at least two elements and some other element $y$ of $A$ with $xy+1\equiv0\pmod p$ for $x$ in the class. For such $x,x'$ and $y$, Lemma~\ref{lem:val} shows that $p^2$ divides $xy+1$ and $x'y+1$, so $p^2\mid(x-x')y$ and $x\equiv x'\pmod{p^2}$: a linked class lies in one residue class modulo $p^2$ and has at most $p^{k-2}$ elements. A class with $c^2+1=0$ and at most two elements is covered by the term $+2$. The remaining classes with at least two elements have $c^2+1$ a nonzero square and no partner among the classes that occur, so they form a strong tuple with nonzero squares: there are at most $W(p)$ of them, with at most $p^{k-1}$ elements each. All classes that occur form a Diophantine tuple in $\F_p$, so there are at most $T$ of them.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:growth}]
In Theorem~\ref{thm:p2}, a class of $S$ that counts $p$ has $c^2+1$ a nonzero square and no partner in $S$, so $cd+1$ is a nonzero square for any two such classes, equal or not. They form a strong Diophantine tuple in the sense of~\cite{KYY}, so there are at most $W(p)\le\sqrt{(p-1)/2-3/4}+1/2$ of them by~\cite[Theorem~1.5(1)]{KYY}. Every other class counts at most $2$, and $|S|\le\sqrt{p-1}+4$ by~\cite[Theorem~1.5(2)]{KYY}. Hence $\val(S)\le pW(p)+2|S|$.
\end{proof}

\section{Shifts}\label{sec:shift}

\begin{proof}[Proof of Theorem~\ref{thm:shift}]
The proof of Theorem~\ref{thm:p2} uses the number $1$ in $ab+1$ only through the fact that $1$ is a nonzero square modulo $p$. With $t$ in its place, the class arguments are unchanged. For a multiple $x$ of $p$ and a unit $y$, $xy+t\equiv t\pmod p$, and for two multiples $xy+t\equiv t\pmod{p^2}$. If $t$ is a square modulo $p$, all nonzero multiples fit with everything, as before. If not, a good set containing a multiple of $p$ has only that one element, and a larger good set has no multiples of $p$.
\end{proof}

\section{Computations}\label{sec:comp}

A good set modulo $n$ is a clique in the graph on the nonzero residues in which $a$ and $b$ are joined when $ab+1$ is a square, so $M(n)$ is a clique number. We computed it with exact branch-and-bound clique searches. The programs were written separately by Claude and by the agents Bonnie and Floyd. For $p\le47$ the values in Table~\ref{tab:p2} were found by Claude's program and by Bonnie's; for $53\le p\le67$ by Claude's and Floyd's; for $p=71$ by all three; and for $p=73$ by Floyd's and Bonnie's. The largest sets printed by Floyd's program, and by Bonnie's for $p=71$ and $73$, were checked pair by pair by a separate short program. Some of the programs search only among the units and then add the $p-1$ nonzero multiples of $p$, which can be added to every good set of units modulo $p^2$ (see the construction above). Every value in Table~\ref{tab:p2} was found by two of these programs. The values for $p\ge37$ were predicted from Theorem~\ref{thm:p2} before the searches that confirmed them were run. We computed $M(n)$ for all $n\le150$, $M(p^3)$ for $p\le13$, $M(2^k)$ for $k\le10$, $M(3^k)$ for $k\le6$, and $M(5^4)$, $M(5^5)$, $M(7^4)$; all agree with the theorems. For shifts we computed $M_{-1}(n)$ for $n\le150$ and the values of Theorem~\ref{thm:shift} listed after it, each with the clique problem modulo $p$ and with a direct search modulo $p^2$. The tables and programs are in the same repository as this document.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:two} for $k\ge3$ (the cases $M(2)=1$ and $M(4)=2$ are checked by hand and by computer only), Theorems~\ref{thm:three} and~\ref{thm:p2}, the two bounds of Theorem~\ref{thm:pk} in a more explicit form (the lower bound for every strong tuple $S$, giving $(|S|+1)p^{k-1}-1$; the upper bound with a strong tuple $S$ taken from the set, and with $T$ replaced by the number of nonzero classes modulo $p$ that the set meets; that these classes form a Diophantine tuple, so that there are at most $T$ of them, is not formalized), both directions of Theorem~\ref{thm:shift}, and the symmetry $M_t(n)=M_{-t}(n)$ are verified in Lean~4 (version 4.33.1) with Mathlib. The definition of a good set is a short frozen file, and a separate check file restates every theorem from the definitions alone and prints the axioms used; only the three standard axioms of Lean's logic appear. The bound on $T$ from~\cite{KYY}, and with it the error term of Theorem~\ref{thm:pk} and Corollary~\ref{cor:growth}, are not formalized. The Lean files are in the same repository as this document, \url{https://github.com/capnrob97/diophantine-tuples-mod-prime-powers}. The same statements are also on prove2.me, which checks every proof again on its own computers; there each statement has its own page, so the files are packaged differently:
\begin{center}\begin{tabular}{ll}\toprule Result & prove2.me page\\\midrule
Theorem~\ref{thm:two}, $k\ge3$ & \href{https://prove2.me/theorems/f3039afe-7114-555a-9fc2-d3057b1055e6}{\texttt{two\_exists}}, \href{https://prove2.me/theorems/f49fbb05-6d77-5571-b8c0-b2b0599ea8dc}{\texttt{two\_bound}}\\
Theorem~\ref{thm:three} & \href{https://prove2.me/theorems/d53ebc41-36bf-5343-8396-96b0066bed8f}{\texttt{three\_exists}}, \href{https://prove2.me/theorems/ff27d3d2-4419-568b-b0f1-9bb239b070a3}{\texttt{three\_bound}}\\
Theorem~\ref{thm:p2} & \href{https://prove2.me/theorems/6fbbfac3-d5dd-5793-be1c-0496e2da98c1}{\texttt{p2\_formula}}\\
Theorem~\ref{thm:pk} & \href{https://prove2.me/theorems/8dff2000-e836-5f9f-a977-6db961c260a4}{\texttt{upper\_bound\_pk}}, \href{https://prove2.me/theorems/7b69cfd4-b9d9-5e3a-bcf9-faf714b62841}{\texttt{lower\_bound}}\\
Theorem~\ref{thm:shift} & \href{https://prove2.me/theorems/ee23383e-ac48-57d3-a443-3e7f659ddf56}{\texttt{upper\_bound\_p2\_t}}, \href{https://prove2.me/theorems/5d0f8b21-656d-5103-a671-89e8c6ea8c7f}{\texttt{lower\_bound\_p2\_t}}\\
$M_t(n)=M_{-t}(n)$ & \href{https://prove2.me/theorems/0b27b574-b4ee-56e9-bb7f-1c4634a5e7eb}{\texttt{goodT\_neg}}\\\bottomrule\end{tabular}\end{center}

\section{Use of AI systems}\label{sec:ai}

AI systems did most of the technical work in this paper, and we say this plainly. Claude (Anthropic), working as Claude Code, chose the question, found the formulas and most of the arguments, wrote the Lean statements and its own search programs, planned the formal proofs, checked all results and drafted this text. Clyde, a local agent (OpenClaw with the model Qwen4-35B-A3B), wrote most of the Lean proofs from statements and hints; in the last part of the proof of Theorem~\ref{thm:shift}, Claude applied a three-line tactic correction that Clyde had diagnosed. Bugsy, a second local agent (Hermes Agent with the model Qwen4-35B-A3B), assembled the Lean proof of the upper bound in Theorem~\ref{thm:p2} and computed tables. Floyd and Bonnie, two more local agents (Hermes Agent with Qwen models), wrote separate search programs and computed tables. The author directed the work, takes full responsibility for the content, and is not a professional mathematician. No mathematician has reviewed the work so far.

\begin{question}
How fast does $W(p)$ grow? For $p<75$ it lies between about $0.5\sqrt p$ and $0.6\sqrt p$, while Corollary~\ref{cor:growth} gives only $W(p)\le\sqrt{p/2}+O(1)$. Is $W(p)\ge c\sqrt p$ for some $c>0$?
\end{question}

\begin{question}
Find the exact lower-order term of $M(p^k)$ for $k\ge3$. In our data it comes from a class with $c^2+1\equiv0\pmod p$, and its size behaves like the clique number of a Paley-type graph on $p$ vertices.
\end{question}

\begin{question}
Describe $M(n)$ for composite $n$ with several prime factors. The product rule $M(ab)=M(a)M(b)$ for coprime $a,b$ fails in most cases we computed.
\end{question}

\end{document}